\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,hmargin=1.08in,top=1in,bottom=1in,headsep=.19in]{geometry}
\usepackage{amsmath,amssymb,amsthm,libertine}
\usepackage[libertine]{newtxmath}
\usepackage{microtype,booktabs,xcolor}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
pdfauthor={Josh Winters},
pdftitle={Negative type for integrated obstacle potentials on finite networks},
pdfsubject={Electrical networks and metric geometry},
pdfkeywords={effective resistance, obstacle problem, negative type, Schur complement}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\newcommand{\HH}{\mathcal H}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\ifdefined\pdfglyphtounicode
  \newcommand{\mapdelimiter}[2]{%
    \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
    \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
  \mapdelimiter{parenleft}{0028}\mapdelimiter{parenright}{0029}
  \mapdelimiter{bracketleft}{005B}\mapdelimiter{bracketright}{005D}
  \mapdelimiter{floorleft}{230A}\mapdelimiter{floorright}{230B}
  \mapdelimiter{ceilingleft}{2308}\mapdelimiter{ceilingright}{2309}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{summationtext.1}{2211}
  \mapdelimiter{braceleft}{007B}\mapdelimiter{braceright}{007D}
\fi
\allowdisplaybreaks[1]
\begin{document}
\title[Negative type for integrated obstacle potentials]{Negative type for integrated obstacle\\ potentials on finite networks}
\author{Josh Winters}
\address{FriendMachine}
\date{30 December 2026}
\begin{abstract}
Ground each vertex of a finite conductance network in turn and
record the nonnegative obstacle potentials as rows of a matrix.
We integrate these matrices against an inverse cubic weight along
a ray of loads determined by two positive probabilities. If the
first probability is the resistance equilibrium and the second
dominates one quarter of it, the symmetrized integral has strict
negative type. We give a quantitative comparison with effective
resistance. At each individual load the symmetrized potentials
satisfy Ptolemy's inequality, even on strongly connected directed
networks. For undirected networks with positive resistance
equilibrium we obtain strict negative type of the integral on
every set of at most six vertices for arbitrary positive ratios.
A local criterion permits arbitrarily small ratios on connected
components of up to five vertices.
The proof combines an energy identity over all grounds with a
triangular representation of the obstacle matrix. Truncating the
integral at the load of total mass zero can destroy negative type
even on a complete graph with ratios arbitrarily close to one.
\end{abstract}
\maketitle

\section{Grounding a network at every vertex}

For unit current entering at one vertex of a network and leaving
at another, the voltage drop is the effective resistance. It is a
squared Euclidean distance. Consider a distributed load instead,
with one vertex held at zero and all potentials constrained to be
nonnegative. Moving the ground produces a table of voltages. Each
row now has its own set of vertices at the obstacle, so one cannot
in general compute the table from a single inverse Laplacian.
When does averaging the two directions again give squared Euclidean
distances?

Let $V$ have $n\ge2$ elements. Take symmetric conductances
$c_{ij}\ge0$ with $c_{ii}=0$ and connected graph of positive
edges. Write
\[
 (Lf)_i=\sum_j c_{ij}(f_i-f_j),\qquad K=L^+,\qquad
 R_{ij}=(e_i-e_j)^\top K(e_i-e_j),
\]
where $K$ inverts $L$ on $\HH=\one^\perp$ and kills constants.
A vector $p$ of sum one is the \emph{resistance equilibrium}
if $Rp$ is constant. This vector is unique and can have negative
coordinates. We will use its expression in terms of the incident
edges, also known as node resistance curvature
\cite{DL,Curvature}.

For $b\in\R^V$ let $U^k=U^k(b)$ minimize
$f^\top Lf/2-b^\top f$ subject to $f\ge0$ and $f_k=0$.
The form is positive definite on $f_k=0$, so the minimizer
exists and is unique. The coordinate conditions are
\begin{equation}\label{obstacle}
 U^k_k=0,\quad U^k\ge0,\qquad
 (LU^k)_i\ge b_i,\quad U^k_i((LU^k)_i-b_i)=0\quad(i\ne k).
\end{equation}
They suffice by convexity. Put $O(b)_{ki}=U^k_i(b)$.

The obstacle also has a least action interpretation. Among
nonnegative $f$ vanishing at $k$ with $Lf\ge b$ off $k$,
$U^k$ is the componentwise least. A positive maximum of
$U^k-f$ would propagate to the ground, since $L(U^k-f)\le0$
wherever this difference is positive. Compare the least action
principle for divisible sandpiles in Levine et al.\
\cite[Proposition~2.5]{LMRU}. In our setting we keep the network
fixed and compare the responses for all choices of the ground.

Assume now that $p$ is strictly positive and let $x$ be any
strictly positive probability on $V$. Our object is
\begin{equation}\label{integral}
 F=F(p,x)=2\int_0^\infty O(tp-x)\,\frac{dt}{t^3}.
\end{equation}
Below $m=\min_i r_i$, where $r_i=x_i/p_i$, all entries vanish.
At infinity the entries grow at most linearly, by comparing the
minimum with the value at zero and using positive definiteness
on each grounded subspace. Continuity follows by the same bound
and uniqueness along convergent sequences of loads.

The power in \eqref{integral} makes a linear hinge of threshold
$s>0$ contribute its reciprocal,
$2\int_s^\infty (t-s)t^{-3}\,dt=1/s$. This gives the normalization
$Fx=(p^\top Rp/2)\one$ for every $x$, as we show in
Section~\ref{sec:integrate}. At $x=p$ the table itself is $R/2$.
Indeed, above $t=1$ the grounded linear solution for load
$(t-1)p$ has column of values $(t-1)R_{\cdot k}/2$ by
\eqref{equilibrium} below, and is nonnegative.

Thus the choice of weight keeps each row mean fixed as the
sampling law $x$ changes. Even a single edge of conductance $c$
already gives a nonsymmetric example. Here $p=(1/2,1/2)$,
$F_{12}=1/(4cx_2)$ and $F_{21}=1/(4cx_1)$, since the only free
voltage with ground 1 is $(t/2-x_2)_+/c$. A question about
the two-point average then arises on any network. Can one
increase it by replacing independent draws from $x$ with a
positive semidefinite coupling? Corollary~\ref{couplings}
answers this in the range of our comparison.

We say a table $M$ has \emph{negative type} if
$z^\top Mz\le0$ for every $z\in\HH$, with strictness meaning
strict inequality for $z\ne0$. Only its symmetric part enters.
For a symmetric zero-diagonal table this is equivalent to being a
table of squared Euclidean distances, as in~\cite{Deza}. Indeed for
$P=I-\one\one^\top/n$, the Gram matrix $-PMP/2$ realizes the
distances when positive semidefinite. The converse follows by
expanding the squares.

\begin{theorem}\label{main}
Let $p$ be the strictly positive resistance equilibrium and $x$
a strictly positive probability. Set $u_+=\max(u,0)$ and put
\[
 H(t)=\left(\sum_i p_i(t-r_i)_+^2\right)^{1/2},\qquad
 J=\int_0^1 \big[t^{-3}+(2-t)^{-3}\big]H(t)\,dt.
\]
For $z\in\HH$,
\begin{equation}\label{global}
 -z^\top Fz\ \ge\ (1-J/\sqrt2)\,z^\top Kz,\qquad
 J\le\frac{(1-m)^2}{m(2-m)}.
\end{equation}
In particular $F$ has strict negative type if
$m\ge 1-\sqrt{2-\sqrt2}$. At $x\ge p/4$ the coefficient
of $z^\top Kz$ exceeds $9/100$.
\end{theorem}

The comparison is uniform in the size of the graph. It means
that one can subtract $(1-J/\sqrt2)R/2$ from the symmetric
part of $F$ and retain squared Euclidean distances, since
$-z^\top Rz=2z^\top Kz$ on $\HH$. Section~\ref{sec:local}
gives a smaller error by examining connected components of
the positive set of a single obstacle problem. The ingredient
allowing larger components is Theorem~\ref{ptolemy}, a four-point
inequality for potentials at a common load. Theorem~\ref{sixbound}
then gives a uniform lower bound on all zero-sum tests supported
on at most six vertices, even as $\min_i x_i/p_i$ tends to zero.
The local result has a different consequence for larger supports.
One can remove an arbitrary fraction less than one of the
mass at each vertex in groups of up to five with no edges
between groups, leaving at least one outside vertex. Send
the removed mass to the first vertex outside the union visited
by a conductance random walk.
Section~\ref{sec:cutoff} exhibits a complete graph for which
the portion $0<t<1$ of \eqref{integral} fails negative type.

The proof starts at a single arbitrary load. We compare the
change of potentials between adjacent grounds with a multiple
of the potential of a unit current between them. Summing the
errors over the edges gives an exact identity. A common order
of elimination then forces a loss in the symmetric part of the
matrix to cost at least as much again in its skew part.

\section{An identity over all grounds}

Here the equilibrium may be signed and is denoted by $\pi$.
With $d_i=K_{ii}$ the expansion
$R=d\one^\top+\one d^\top-2K$ gives
\begin{equation}\label{equilibrium}
 LR=2(\pi\one^\top-I),\qquad
 \pi=\one/n+Ld/2,\qquad
 \pi_i=1-\tfrac12\sum_j c_{ij}R_{ij}.
\end{equation}
The last equality reads the diagonal of the first. For any
vector $q$ of sum one, $LRq=2(\pi-q)$, proving the claimed
characterization and uniqueness.

Positivity excludes cut vertices. Indeed, if removing $i$
produces components $C$, set $c_C=\sum_{j\in C}c_{ij}$.
For $j\in C$ we have $R_{ij}\ge1/c_C$ by testing
\eqref{variational} below with $f=\one_C/c_C$ and $z=e_j-e_i$.
Each component contributes at least one to
$\sum_j c_{ij}R_{ij}$, giving $\pi_i\le0$ when there are two
or more components. In particular no tree on three or more
vertices meets the positivity hypothesis. The identity below
and Theorem~\ref{level} apply to every connected network.

Fix $b\in\R^V$. Define the extracted current at each ground
and the vector of slacks by
\[
 \theta_i=(b_i-(LU^i)_i)_+,\qquad
 \sigma^i=LU^i-b+\theta_i e_i .
\]
Then $\sigma^i\ge0$, $(\sigma^i)^\top U^i=0$ and
$\theta_i\sigma^i_i=0$. The slack at a ground of zero current
can be positive. Summing the equation for $\sigma^i$ gives
$\theta_i\ge a$, where $a=(\one^\top b)_+$.
Write
\[
 \lambda_{ij}=(\theta_i+\theta_j)/2,\qquad
 D^{ij}=K(e_j-e_i),\qquad \norm{f}_L^2=f^\top Lf.
\]

\begin{proposition}\label{identity}
For any load the following identity holds.
\begin{align}
 \mathcal D(b)&:=\sum_i\theta_i(b_i-\pi_i\theta_i)\notag\\
 &=\sum_{i<j}c_{ij}\Big[
   \norm{U^i-U^j-\lambda_{ij}D^{ij}}_L^2
     +\tfrac14(\theta_i-\theta_j)^2 R_{ij}\notag\\
 &\hspace{43mm} +(\sigma^i)^\top U^j+(\sigma^j)^\top U^i\Big].
 \label{identityeq}
\end{align}
In particular $\mathcal D(b)\ge0$.
\end{proposition}
\begin{proof}
Complementarity gives
\[
 \norm{U^i-U^j}_L^2
 =\theta_i U^j_i+\theta_j U^i_j
        -(\sigma^i)^\top U^j-(\sigma^j)^\top U^i.
\]
The energy pairing of $U^i-U^j$ with $D^{ij}$ equals
$U^i_j+U^j_i$ and $\norm{D^{ij}}_L^2=R_{ij}$. Thus the bracket
in \eqref{identityeq} reduces to
\[
 -\theta_i U^i_j-\theta_j U^j_i+
                 (\theta_i^2+\theta_j^2)R_{ij}/2 .
\]
For each $i$, $\theta_i\sum_j c_{ij}U^i_j=
\theta_i(\theta_i-b_i)$ by $\theta_i\sigma^i_i=0$.
Summing the remaining resistance terms by \eqref{equilibrium}
gives the result.
\end{proof}

Let $B$ have one row $\sqrt{c_{ij}}(e_i-e_j)^\top$ per
positive edge $i<j$. Since $B^\top B=L$, the operator
$X=BK^{1/2}$ is an isometry on $\HH$. Take symmetric square
roots throughout. On $\HH$ set
\[
 A=-L^{1/2}O(b)L^{1/2},\qquad
 Q=X^\top\diag(\lambda_{ij})X .
\]
Then
\begin{equation}\label{frobenius}
 Q\succeq aI,\qquad \norm{A-Q}_{\mathrm F}^2\le\mathcal D(b)
\end{equation}
in Frobenius norm. Indeed the squared norm of
$-BO(b)L^{1/2}-\diag(\lambda_{ij})X$ is exactly the sum of
the first terms in the brackets of \eqref{identityeq}, with
their conductance weights. Left multiplication by $X^\top$
is a contraction and gives $A-Q$.

\section{A common elimination order}\label{sec:order}

We give an orthonormal basis of $\HH$ in which $A$ is upper
triangular and every diagonal entry is at least $a$. To keep
track of all levels of a ray at once, use
$b=tq-y$ with $q$ a strictly positive probability and $y$ any
real vector. This also represents any prescribed load, for
example with $t=0$ and $y=-b$.

The Schur complements below are the successive single-vertex
Kron reductions of the network, as in D\"orfler and
Bullo~\cite{Kron}. We choose the order using the changing loads.
Start from $L$ and columns $w_j=e_j$ for the remaining vertices.
At each step choose a vertex $i$ of minimum ratio
\[
 s_i=\frac{w_i^\top y}{P_i},\qquad P_i=w_i^\top q.
\]
In the \emph{free order} all remaining vertices are eligible.
In the order grounded at $k$ exclude $k$ from the choice.
Stop with one vertex. In the current Laplacian let $l_i$ be
the diagonal at $i$ and let $h_i(j)$ be the conductance from
$i$ to $j$ divided by $l_i$. Extend this probability by zero
on $i$ and earlier vertices. Put $u_i=e_i-h_i$.
Pass to the Schur complement at $i$ and update the remaining
columns by
\begin{equation}\label{update}
 w_j\longleftarrow w_j+h_i(j)w_i .
\end{equation}
Symbols with a pivot subscript refer to the values at elimination.
The Schur complement adds conductance $l_i h_i(j)h_i(k)$
between distinct surviving vertices $j,k$, preserving connectivity.
All columns remain nonnegative, with restriction to the remaining
set equal to their own coordinate vectors. Each new ratio is
a weighted average of the old ratio and the pivot ratio, so
the successive pivot ratios are nondecreasing. In the free order
the last column is $\one$ by conservation of their sum and
the last ratio is $\one^\top y$.

For either order, extend the current Laplacian by zeros at
eliminated vertices. Its column at a surviving vertex $j$
is $Lw_j$ by induction using \eqref{update}. In particular
$Lw_i=l_i u_i$ at each pivot. The Schur step subtracts
$l_i u_i u_i^\top$, whence
\begin{equation}\label{pivots}
 L=\sum_{i\text{ pivot}}l_i u_i u_i^\top,\qquad
 w_j^\top u_i=\mathbf 1_{i=j}\quad(i,j\text{ pivots}).
\end{equation}
For the second identity, earlier columns vanish on the support
of $u_i$ and the update at $i$ makes all later columns orthogonal
to $u_i$.

\begin{lemma}\label{hinges}
In the order grounded at $k$ the obstacle solution is
\begin{equation}\label{hingeeq}
 U^k(tq-y)=\sum_{i\text{ pivot}}\frac{P_i}{l_i}(t-s_i)_+w_i.
\end{equation}
Replacing $(t-s_i)_+$ by $t-s_i$ gives the solution with the
same ground and no sign constraint.
\end{lemma}
\begin{proof}
Take the prefix of pivots with $s_i<t$. At each such pivot
the current load at $i$ is $w_i^\top b=P_i(t-s_i)$.
Indeed subtracting $P_i(t-s_i)u_i$ from the residual load
clears its $i$ entry and updates the others by \eqref{update}
paired with $b$. Since $Lw_i=l_i u_i$, the residual at the
end of the prefix is $b-LU$ for the proposed sum $U$.
It vanishes on the prefix and is nonpositive at every remaining
nonground vertex by the stopping rule. The vector $U$ is
positive on the prefix and zero elsewhere. This verifies
\eqref{obstacle}. Taking every pivot with its signed coefficient
clears every nonground equation.
\end{proof}

\begin{lemma}\label{triangular}
In the free pivot order the vectors $f_i=\sqrt{l_i}K^{1/2}u_i$
form an orthonormal basis of $\HH$. In this basis $A$ is upper
triangular with diagonal at least $a$.
\end{lemma}
\begin{proof}
The $n-1$ vectors satisfy $\sum_i f_i f_i^\top=P$ by
\eqref{pivots}, proving orthonormality. For each ground $k$
let the grounded order follow the free choices until $k$
would be selected. Any minimizing free choice other than $k$
remains a minimizer when $k$ is ineligible. All pivot data
therefore agree on this prefix. Later choices can differ and
ties do not affect the obstacle solution by uniqueness.
For any function $g$ let $M_g$ have rows
given by the transposes of the sums in \eqref{hingeeq} with
$g(s_i)$ in place of $(t-s_i)_+$. If $k$ occurs later than
$i$ in the free order, \eqref{pivots} gives
\[
 (M_g u_i)_k=P_i g(s_i)/l_i.
\]
This is the same at all later vertices. Since $u_j$ sums to
zero and is supported on those vertices, $u_j^\top M_g u_i=0$
for every later pivot $j$. The entry in position $(j,i)$ of
$-L^{1/2}M_gL^{1/2}$ in our basis is
$-\sqrt{l_i l_j}\,u_j^\top M_g u_i$. If $g\ge0$, its diagonal
is nonnegative, since $M_g$ is entrywise nonnegative with zero
diagonal and
\[
 -l_i u_i^\top M_g u_i=P_i g(s_i)+l_i(M_g h_i)_i .
\]

For $g(s)=t-s$, Lemma~\ref{hinges} gives
$LM_g^\top=b\one^\top-(\one^\top b)I$ after restoring the
ground equations by summation. Multiplying on the left by
$K^{1/2}$ and on the right by $L^{1/2}$ and transposing shows
that the associated operator on $\HH$ is $(\one^\top b)I$.
Apply the diagonal estimate both to $(t-s)_+$ and to its
difference from $t-s$, namely $(s-t)_+$. This gives the
lower bound $\max(0,\one^\top b)$.
\end{proof}

\begin{theorem}\label{level}
On any connected network, for any real load $b$ and $z\in\HH$,
\begin{equation}\label{leveleq}
 -z^\top O(b)z\ge
 \big(a-\sqrt{\mathcal D(b)/2}\big)z^\top Kz .
\end{equation}
\end{theorem}
\begin{proof}
Suppose a unit vector $f\in\HH$ satisfies $f^\top Af=a-d$
with $d>0$. By \eqref{frobenius}, the symmetric part of $A-Q$
has Frobenius norm at least $d$. In the basis of
Lemma~\ref{triangular}, deleting the diagonal of the symmetric
part of $A$ gives a matrix whose quadratic form at $f$ is
at most $-d$, so its Frobenius norm is also at least $d$.
For an upper triangular matrix this last norm equals that
of its skew part, since the entries above the diagonal agree
and those below differ by sign. As $Q$ is symmetric, the skew
part of $A-Q$ therefore has norm at least $d$. The two parts
are orthogonal, giving $2d^2\le\mathcal D(b)$.
Test the resulting bound on $K^{1/2}z$, using
$L^{1/2}K^{1/2}z=z$.
\end{proof}

\section{Integration along a ray}\label{sec:integrate}

\begin{proof}[Proof of Theorem~\ref{main}]
Put $b=tp-x$, $a=(t-1)_+$ and $\delta_i=\theta_i-a\ge0$.
Since $a\sum_i(b_i-ap_i)=0$, the current identity gives
\begin{align}
 \mathcal D(b)&=\sum_i p_i\delta_i
    \big(1-|1-t|-r_i-\delta_i\big)\notag\\
 &\le\tfrac14 H(1-|1-t|)^2 .\label{square}
\end{align}
Indeed the maximum of $v(u-v)$ over $v\ge0$ is $u_+^2/4$.
Subtracting $a$ from each current makes the error vanish
for $t\ge2-m$. Integrate \eqref{leveleq} with weight $2/t^3$.
The main term contributes $2\int_1^\infty(t-1)t^{-3}\,dt=1$.
Reflecting the part of the error above one by $t\mapsto 2-t$
gives $J/\sqrt2$, as claimed.

The inequality $H(t)\le(t-m)_+$ and the integrals
\[
 \int_m^1\frac{t-m}{t^3}\,dt=\frac{(1-m)^2}{2m},\qquad
 \int_m^1\frac{t-m}{(2-t)^3}\,dt=\frac{(1-m)^2}{2(2-m)}
\]
give the second bound in \eqref{global}. For $m<1$ some
$r_i>1$ since $\sum_i p_i r_i=1$, so the integrated bound is
strict. The upper bound equals $\sqrt2$ at
$m=1-\sqrt{2-\sqrt2}$ and decreases to zero at one.
At $m=1/4$ it equals $9/7$, giving the stated margin.
\end{proof}

If $\rho=\sum_{r_i<1}p_i$, the same argument gains a factor
$\sqrt\rho$ in the upper bound on $J$. The full distribution
of the ratios can thus matter even when one site has a very
small ratio.

\begin{corollary}\label{couplings}
Let $B_0$ be a symmetric positive semidefinite matrix with
$B_0\one=x$. Then
\[
 \sum_{i,j}(B_0)_{ij}F_{ij}
 \le \tfrac12 p^\top Rp
     -(1-J/\sqrt2)\tr\big(K(B_0-xx^\top)\big).
\]
In particular, if $J<\sqrt2$, independent sampling uniquely
maximizes the mean of $F$ among positive semidefinite couplings
with marginal $x$.
\end{corollary}
\begin{proof}
Using $q=p$, $y=x$ in the order grounded at $k$ gives
\[
 (Fx)_k=\sum_{i\text{ pivot}}\frac{P_i}{l_i s_i}w_i^\top x
       =\sum_{i\text{ pivot}}P_i^2/l_i .
\]
Here the first equality integrates \eqref{hingeeq} and the
second uses $w_i^\top x=P_i s_i$. The grounded linear solution
for load $p$ is $\sum_i(P_i/l_i)w_i$ by the same elimination
with no sign constraint. By \eqref{equilibrium} it is also
$R_{\cdot k}/2$. Pairing with $p$ proves
$(Fx)_k=(Rp)_k/2=p^\top Rp/2$.
Now $B_0-xx^\top$ is positive semidefinite by Cauchy--Schwarz
in the form of $B_0$, since $\one^\top B_0\one=1$. It kills
constants. Apply \eqref{global} to an orthonormal eigenbasis
of its range, weight by the corresponding eigenvalues and
add $x^\top Fx$. The trace
term is strictly positive unless $B_0=xx^\top$.
\end{proof}

\section{Ptolemy's inequality and tests on six vertices}\label{sec:ptolemy}

At a single level we can compare rows without using resistance.
For this section's first result, allow the conductances $c_{ij}$
to be directed, with the graph of positive arcs strongly connected.
Keep $(Lf)_i=\sum_j c_{ij}(f_i-f_j)$ and $c_{ii}=0$. Fix any
real load $b$ and a possibly empty set $B$ of permanent grounds.
Define $U^k$ by \eqref{obstacle} with zero values on
$B\cup\{k\}$ and the Laplacian conditions imposed only outside
this set. Write $W_{ki}=U^k_i$ and $D=W+W^\top$.

These solutions exist and are unique. For a fixed ground set,
a function nonpositive there with $Lf\le0$ wherever $f>0$
has no positive maximum. Such a maximum would propagate along
every outgoing arc until reaching a ground. Hence the linear
Dirichlet matrix on the remaining vertices is invertible,
by applying this principle to both signs of a null vector.
The solution with zero boundary and load $b_+$ off the boundary
is nonnegative by the same principle. Starting at zero, keep
the boundary fixed and iterate simultaneously off it by
\[
 f_i\longleftarrow
 \left(\frac{b_i+\sum_j c_{ij}f_j}{\sum_j c_{ij}}\right)_+ .
\]
The map preserves order and the linear solution bounds the
iterates from above. Their increasing limit satisfies the
obstacle equations. The difference of two solutions has
nonpositive Laplacian wherever positive, proving uniqueness
by comparison in both directions.

\begin{theorem}\label{ptolemy}
For every such directed network, load and permanent ground set,
$D$ is a pseudometric satisfying Ptolemy's inequality. For any
four vertices labeled $0,1,2,3$,
\begin{equation}\label{quartet}
 D_{01}D_{23}\le D_{02}D_{13}+D_{03}D_{12}.
\end{equation}
\end{theorem}
\begin{proof}
The common load gives the following comparison. For
$\alpha,\beta,\tau\ge0$,
\begin{equation}\label{tworows}
 (\alpha+\beta)U^k\le\alpha U^i+\beta U^j+\tau\one
\end{equation}
holds everywhere if it holds at $i,j$. Indeed, where the
left side minus the right is positive, $U^k$ is positive.
The difference thus has nonpositive Laplacian there, since
the two sides use the same total coefficient of $b$. The
maximum principle proves \eqref{tworows}. Taking $i=j$,
$\alpha=1$, $\beta=0$ and $\tau=W_{ki}$ gives
$W_{kl}\le W_{ki}+W_{il}$. Consequently $D$ is a pseudometric.

For \eqref{quartet} repeated indices are immediate. On four
distinct vertices write the entries of $W$ as
\[
 \begin{pmatrix}
 0&a&e&f\\
 b&0&g&i\\
 j&k&0&c\\
 \ell&m&d&0
 \end{pmatrix},
\]
where the letters, including $b$, now denote scalars. We compare
each row with the two rows of the opposite pair in $01\mid23$.
For row 2 put
\[
 h_2=aj+bk-ab,\qquad
 R_2=(k+b-j)f+(j+a-k)i-(a+b)c .
\]
Define $h_r,R_r$ for the other rows by relabeling, taking
$r$ to be the tested row and its partner the tested column.
The order of the opposite pair does not affect the expressions.

If $h_2\ge0$, compare row 2 with rows 0 and 1 using
$(\alpha,\beta,\tau)=(k+b-j,j+a-k,h_2)$.
The weights are nonnegative by the directed triangles.
The tests at 0 and 1 are equalities, so column 3 gives
\begin{equation}\label{highrow}
 R_2+h_2\ge0 .
\end{equation}
If $h_2<0$, then $a>k$ and $b>j$. Take $\tau=0$ and use
the weight pairs $(k,a-k)$ and $(b-j,j)$. At one boundary
vertex there is equality and at the other the slack is $-h_2$.
Thus
\begin{equation}\label{lowrow}
 ac\le kf+(a-k)i,\qquad bc\le(b-j)f+ji .
\end{equation}

Write $\Pi$ for the right side of \eqref{quartet} minus the
left. If $h_2,h_3\ge0$, expansion gives
\begin{align*}
 \Pi={}&(R_2+h_2)+(R_3+h_3)\\
       &+(e+k-a)(i+\ell-b)+(f+m-a)(g+j-b)\ge0
\end{align*}
by \eqref{highrow} and the directed triangles. Exchanging
the pairs gives the same conclusion for $h_0,h_1\ge0$.
Three negative $h_r$ are impossible. After relabeling, if
$h_2,h_3<0$ then $k,m<a$, whereas $h_0<0$ would imply
$ca\le fk+(c-f)m$ with $0\le f<c$ by \eqref{lowrow}.

It remains to consider $h_2,h_0<0$ and $h_1,h_3\ge0$, up
to relabeling. To group the triangle differences, put
\begin{align*}
 P&=b-j+k, & Q&=d-e+f, & I&=e+j,\\
 E&=e+k-a, & F&=j+f-c, & G&=g+j-b,\\
 H&=\ell+e-d, & X&=P+G=k+g, & Y&=Q+H=f+\ell,\\
 y&=b+c-j-i, & z&=d+a-e-m .
\end{align*}
All these quantities except possibly $y,z$ are nonnegative.
The triangles also give $X-E=a+g-e\ge0$, $Y-F=c+\ell-j\ge0$,
$y\le P$ and $z\le Q$. Substitution gives
\begin{equation}\label{mixedrows}
 \Pi=XY-(P-E)(Q-F)-I(y+z).
\end{equation}
The second inequality of \eqref{lowrow} for rows 2 and 0 gives
\[
 jy\le(b-j)F\le PF,\qquad ez\le(d-e)E\le QE .
\]
For rows 1 and 3 the inequalities \eqref{highrow} become
\[
 (I-H)y\le G(Y-F),\qquad (I-G)z\le H(X-E).
\]
Hence
\begin{equation}\label{mixedbounds}
 Iy\le G(Y-F)+HP,\qquad Iz\le H(X-E)+GQ .
\end{equation}
Suppose $\Pi<0$. Inserting both upper bounds into
\eqref{mixedrows} gives $PQ<(X-E)(Y-F)$, while inserting
one at a time gives
\[
 Iy>PF+E(Y-F),\qquad Iz>QE+F(X-E).
\]
Since $jy\le PF$ and $ez\le QE$, these strict inequalities
force $e,j>0$. Multiply the first by $j$ and the second by
$e$, and use those bounds again to obtain
\[
 ePF>jE(Y-F),\qquad jQE>eF(X-E).
\]
Both right sides are nonnegative. The strict inequalities
therefore allow cancellation of $ejEF$ after multiplication,
giving $PQ>(X-E)(Y-F)$, a contradiction.
\end{proof}

\subsection*{From four-point inequalities to six-point tests}
We give a short proof of the known inertia bound through seven
points and the resulting negative type through six points
\cite[Theorem~9.1 and Corollary~9.2]{Ercan}.

\begin{lemma}\label{ptinertia}
A symmetric zero-diagonal matrix $M$ of order two through seven
with positive off-diagonal entries satisfying the Ptolemy
inequalities has exactly one positive eigenvalue. Every Ptolemy
pseudometric on at most six points has negative type.
\end{lemma}
\begin{proof}
The largest eigenvalue is positive, and maximizing the quadratic
form on the unit sphere gives a positive eigenvector. Indeed
taking absolute values cannot decrease the form, and the
eigenvector equation then excludes zeros. A second positive
eigenvalue, counting multiplicities, would give a sign-changing
eigenvector orthogonal to this one. Write it as $a-b$ with
positive and negative parts supported on $A,B$ of sizes $m,n$.
For $i\in A$, $j\in B$ put
\[
 X_i=(Ma)_i,\quad U_i=(Mb)_i,\quad
 Y_j=(Mb)_j,\quad V_j=(Ma)_j,\quad T=a^\top Mb .
\]
Then $X_i>U_i>0$ and $Y_j>V_j>0$. Multiply
$M_{ik}M_{jl}\le M_{ij}M_{kl}+M_{il}M_{jk}$ by $a_k b_l$
and sum over $k\in A\setminus\{i\}$, $l\in B\setminus\{j\}$.
This yields
\begin{align*}
 X_iY_j
 &\le M_{ij}(T-a_i U_i-b_j V_j+a_i b_j M_{ij})
      +(U_i-b_j M_{ij})(V_j-a_i M_{ij})\\
 &=U_iV_j+M_{ij}(T-2a_i U_i-2b_j V_j+2a_i b_j M_{ij}).
\end{align*}
The last parenthesis must be positive for every $i,j$, yet its
unweighted sum is $(mn-2m-2n+2)T\le0$ for $m+n\le7$.
This proves the inertia assertion.

For the second assertion identify points at zero distance,
adding their test coefficients. If only one point remains the
result is immediate. Otherwise adjoin one point at constant
distance one from every original point. The original triangles
are precisely the additional Ptolemy inequalities. Let $M$ be
the enlarged table and $e$ the new coordinate vector. For a
zero-sum test extended by zero to a vector $v$, we have
$v^\top Me=e^\top Me=0$. If $v^\top Mv>0$, the form on
$v,e+\epsilon\one$ would be positive definite for small
$\epsilon>0$. Indeed its Gram determinant has linear term
$2\epsilon(v^\top Mv)(e^\top M\one)>0$ and zero constant
term. This contradicts the inertia assertion.
\end{proof}

\begin{corollary}\label{sixsign}
For the directed networks and permanent grounds of
Theorem~\ref{ptolemy}, $z^\top Wz\le0$ for every zero-sum
vector $z$ supported on at most six vertices.
\end{corollary}
\begin{proof}
Apply Lemma~\ref{ptinertia} to the restriction of $D$ to
the support and use $z^\top Dz=2z^\top Wz$.
\end{proof}

This sign is preserved under nonnegative sums and integrals
with finite entries. We use Ptolemy's inequality only before
integration. Return now to symmetric conductances with no
permanent grounds.

\begin{theorem}\label{sixbound}
Under the hypotheses of Theorem~\ref{main}, for every
$z\in\HH$ supported on at most six vertices,
\[
 -z^\top Fz\ge
 \left(1-\frac{1}{4(\sqrt2+1)}\right)z^\top Kz .
\]
In particular $F$ has strict negative type on networks with at
most six vertices, for every strictly positive probability $x$.
\end{theorem}
\begin{proof}
Corollary~\ref{sixsign} gives $-z^\top O(tp-x)z\ge0$ for
all $t$. For $t\ge1$, Theorem~\ref{level}, \eqref{square}
and $H(2-t)\le(2-t)_+$ give a further lower bound with
coefficient $t-1-\alpha(2-t)_+$ in units of $z^\top Kz$,
where $\alpha=1/(2\sqrt2)$. Taking the better bound at each
level gives, for all $t\ge0$, the coefficient
\[
 (1+\alpha)\left(t-\frac{1+2\alpha}{1+\alpha}\right)_+
       -\alpha(t-2)_+ .
\]
Integrating the two hinges against $2\,dt/t^3$ gives
$(1+\alpha)^2/(1+2\alpha)-\alpha/2
=1-1/[4(\sqrt2+1)]$.
\end{proof}

\subsection*{One exceptional vertex}
There is a second case in which a single level has the desired
sign. It allows arbitrarily many vertices when only one of them
can carry negative load or negative resistance equilibrium.

\begin{lemma}\label{sink}
Suppose that, except possibly at one vertex $o$, both $b_i$
and the signed equilibrium $\pi_i$ are nonnegative. Then
$O(b)$ has negative type.
\end{lemma}
\begin{proof}
Write $I=V\setminus\{o\}$, $T=L_{II}$, $G=T^{-1}$,
$d_i=G_{ii}$, $v=Gb_I$ and $c=\one^\top b$. Extend $G,v$
by zeros at $o$. The column $G_{\cdot i}$ solves the grounded
unit current problem with source $i$ and ground $o$, so
$d_i=R_{io}$ and $Td=2\pi_I\ge0$ by \eqref{equilibrium}.
The minimum principle gives $v\ge0$. Indeed a negative
minimum away from the zero boundary would propagate along
every edge to that boundary.

For $k\in I$ put $a_k=\max(c,v_k/d_k)$. The solutions are
\[
 U^o=v,\qquad
 U^k=v-a_k G_{\cdot k}+(a_k d_k-v_k)\one .
\]
The latter vanishes at $k$, has nonnegative value at $o$,
and has Laplacian $b_i\ge0$ at all other vertices. The minimum
principle gives nonnegativity there. The slack at $o$ is
$a_k-c$, whose product with $a_k d_k-v_k$ is zero.
This proves the formulas.

Let $D=\diag(a_k)_{k\in I}$. For $z\in\HH$ the formulas give
$-z^\top O(b)z=z_I^\top DGz_I$. Substituting $z_I=Tw$ reduces
the assertion to $TD+DT\succeq0$. By continuity we may take
$v>0$ on $I$, adding a small positive amount to each $b_i$
there and compensating at $o$. Let $f=d$ for $c\le0$ and
$f=\min(v,cd)$ coordinatewise for $c>0$. Then $f>0$ and
$Tf\ge0$, since taking a coordinatewise minimum preserves
this inequality for a matrix with nonpositive off-diagonal
entries. At each coordinate use the minimizing vector there.
Also $Df=v$ in the first case and $Df=cv$ in the second,
so $TDf\ge0$. Hence $(TD+DT)f\ge0$. Scaling both sides of
the matrix by $\diag(f)$ gives a symmetric matrix with
nonnegative row sums and nonpositive off-diagonals. It is
a Laplacian plus a nonnegative diagonal, as required.
\end{proof}

\section{Localizing to active components}\label{sec:local}

Use the free order for $q=p$, $y=x$ and give the last vertex
ratio $s_i=1$. For $0<t<1$ put
$V_t=\{i:s_i<t\}$. The components below are those of the
\emph{original} graph induced on $V_t$. The last vertex is absent, so the set is proper. It has an
intrinsic description. Stop the free elimination just before
the first ratio at least $t$. As in Lemma~\ref{hinges}, the sum
over that prefix gives a vector $v(t)$ satisfying
\[
 v\ge0,\qquad Lv\ge tp-x,\qquad v^\top(Lv-tp+x)=0
\]
on all vertices. Its positive set is $V_t$. These conditions
determine the vector uniquely. In fact any two minimizers of
the free constrained energy differ by a constant by convexity
and the kernel of $L$. Adding a constant $c$ changes the
objective by $c(1-t)$, so they must coincide. Thus $V_t$ is
independent of choices among ties.

For a component $C$ contract its whole complement to one vertex
$o$, discarding loops and summing parallel conductances.
Denote the signed equilibrium of this wired graph by $p^C$.
For $i\in C$ we have $p_i^C\ge p_i$. To see this, recall
that for $z\in\HH$,
\begin{equation}\label{variational}
 z^\top Kz=\max_f \big(2z^\top f-f^\top Lf\big)
\end{equation}
by completing the square at $Kz$. Wiring restricts $f$ to
be constant on the complement and therefore only decreases
resistances, by taking $z=e_i-e_j$. For every $j$ outside
$C$ this bounds the wired resistance $R^C_{io}$ by $R_{ij}$.
Multiply by $c_{ij}$ before summing over the merged edges
in \eqref{equilibrium} to obtain $p_i^C\ge p_i$.

Let $\mathcal B(t)$ consist of those components $C$ for which
$|C|\ge6$ and $r_i>t$ for at least one $i\in C$. Put
\begin{align*}
 E(t)&=\max_{C\in\mathcal B(t)}
 \left(\sum_{i\in C}\frac{p_i^2}{p_i^C}(t-r_i)_+^2\right)^{1/2},
 &\max\varnothing&=0,\\
 J_*&=\int_0^1\left(\frac{E(t)}{t^3}
                      +\frac{H(t)}{(2-t)^3}\right)dt .
\end{align*}
In particular $E(t)\le H(t)$ and $J_*\le J$.

\begin{theorem}\label{localized}
Under the hypotheses of Theorem~\ref{main},
\[
 -z^\top Fz\ge (1-J_*/\sqrt2)\,z^\top Kz
 \qquad(z\in\HH).
\]
Corollary~\ref{couplings} also holds with $J_*$ in place of $J$.
If $\mathcal B(t)$ is empty for almost every $0<t<\alpha$
with $0<\alpha\le1$, then $J_*<1/\alpha-3/4$.
In particular strict negative type holds for
$\alpha\ge1/(\sqrt2+3/4)$.
\end{theorem}
\begin{proof}
Fix $0<t<1$, write $b=tp-x$ and $v=v(t)$.
Grounding at $k$ can only decrease $v$, since $U^k-v$ has
nonpositive Laplacian wherever positive and is nonpositive
at $k$. The maximum principle applies.
Consequently all grounded solutions vanish outside $V_t$.
On any component not containing $k$ the same Dirichlet obstacle
problem gives the same solution as $v$, by uniqueness with
the complement fixed to zero.

For each component let $V_C$ have rows
$(v-U^k)_C^\top$ for $k\in C$. Subtracting $\one v^\top$
from $O(b)$ now gives a matrix supported on component blocks.
For every $z\in\HH$,
\begin{equation}\label{blocks}
 -z^\top O(b)z=\sum_C z_C^\top V_C z_C,\qquad
 \sum_C z_C^\top L_{CC}^{-1}z_C\le z^\top Kz.
\end{equation}
The inequality restricts \eqref{variational} to vectors
supported on $V_t$, where the principal matrix is block
diagonal with positive definite blocks.

On the wired graph of $C$ prescribe load $b_C$ on $C$ and
$-1$ at $o$. Grounding at $o$ gives $v_C$ with zero at $o$.
For $k\in C$ the values $U^k_C$ extended by zero at $o$
also solve the wired obstacle problem. Indeed the only extra
inequality is at $o$. Summing the equations on the positive
set bounds the outgoing current to $o$ by the sum of positive
loads on $C$, which is at most $t<1$. This verifies that
inequality and also gives zero extracted current for the row
grounded at $o$.

Complete $z_C$ by $-\sum_{i\in C}z_i$ at $o$ to form
$\widehat z$. For the wired table $\widehat O$ and inverse
Laplacian $\widehat K$ on zero sums,
\[
 -\widehat z^\top\widehat O\widehat z=z_C^\top V_C z_C,
 \qquad \widehat z^\top\widehat K\widehat z
                  =z_C^\top L_{CC}^{-1}z_C.
\]
The first equality subtracts the row at $o$, and the second
fixes the value at $o$ to zero in \eqref{variational}.

If $|C|\le5$, the wired graph has at most six vertices, so
Corollary~\ref{sixsign} applies.
If every $r_i\le t$ on $C$, the loads and equilibrium are
nonnegative there, so Lemma~\ref{sink} applies. In either case
$z_C^\top V_C z_C\ge0$. Otherwise the total wired load is
negative and the current at $o$ is zero. Completing the square
in the wired expression of Proposition~\ref{identity} gives
\[
 4\widehat{\mathcal D}\le
 \sum_{i\in C}\frac{(tp_i-x_i)_+^2}{p_i^C}\le E(t)^2.
\]
Here the equilibrium at $o$ may have either sign. Applying
Theorem~\ref{level} on each such component and using
\eqref{blocks} yields
\[
 -z^\top O(tp-x)z\ge-\frac{E(t)}{2\sqrt2}\,z^\top Kz .
\]
The maximum over components suffices because their inverse
energies add in \eqref{blocks}. Integrate this bound below
one and use \eqref{square} and Theorem~\ref{level} above one.
This proves the comparison, and the proof of
Corollary~\ref{couplings} carries over.

Finally $E(t)\le H(t)<t$ for $0<t<1$. Under the stated
emptiness hypothesis,
\[
 J_*<\int_\alpha^1 t^{-2}\,dt+
          \int_0^1\frac{t}{(2-t)^3}\,dt
     =1/\alpha-1+1/4 .\qedhere
\]
\end{proof}

The hypothesis can be tested at one interior point of each
interval cut out by the finitely many $s_i,r_i$ in $(0,\alpha)$,
with endpoints $0,\alpha$ added. In particular it suffices
for strict negative type that every component on
$\{s_i<1/2\}$ have at most five vertices, since the earlier
sets are nested inside it.

\subsection*{Small ratios on many vertices}
Start from $x=p$. Choose a nonempty proper subset $S$ inducing components of size
at most five. Take any $0<x_i\le p_i$ on $S$ and distribute
each removed amount $p_i-x_i$ according to the first vertex
of $S^c$ visited by the conductance walk started at $i$,
adding to the original masses there. The walk steps from $i$
to $j$ with probability $c_{ij}/L_{ii}$ and exits $S$ almost
surely by finite connectedness. Its first exit probabilities
form the matrix $-L_{SS}^{-1}L_{S S^c}$ by conditioning on the
first step. Thus the nonnegative vector
$w_S=L_{SS}^{-1}(p-x)_S$, extended by zero, satisfies
$Lw=p-x$ everywhere. Nonnegativity follows from the minimum
principle. At a positive maximum of $v(t)-w$ we would have
$L(v(t)-w)=(t-1)p<0$, which is impossible. Hence $V_t\subseteq S$
throughout $0<t<1$. Theorem~\ref{localized} gives a coefficient
greater than $1-1/(4\sqrt2)>0.82$, independently of the chosen
ratios. On a unit cycle with $n\ge4$ vertices, $p$ is uniform
by symmetry. For $n\ge6$ use vertices $0,6,12,\ldots<n$ as recipients,
so all cyclic gaps are at most six.

\section{Failure at a hard cutoff}\label{sec:cutoff}

The contribution below level one can have the wrong sign. We
give a counterexample to stopping at the level where
the total load first reaches zero.

\begin{proposition}\label{cutoff}
On the unit complete graph of order $3500$, with uniform
equilibrium $p$, there are positive probabilities $x$ with
$\max_i|x_i/p_i-1|$ arbitrarily small for which
\[
 F_{\le1}=2\int_0^1 O(tp-x)\,\frac{dt}{t^3}
\]
fails negative type, while $F$ has strict negative type.
\end{proposition}
\begin{proof}
Put $N=3500$. Partition the vertices into four classes with
sizes $m_i$, assign a level $u_i$ to each class, and spread
a total $h_i$ uniformly over its members to form a test vector
$z$. Use the following data.
\[
 \begin{array}{crrr}
 \toprule
 i&m_i&u_i&h_i\\
 \midrule
 0&10&0&-35\\
 1&90&5&54\\
 2&700&18&-20\\
 3&2700&190&1\\
 \bottomrule
 \end{array}
\]
Write $\bar u=1503/10$ for the mean level over all vertices
and $b_k=u_i-\bar u$ at a vertex $k$ of class $i$. Both $b$
and $z$ have sum zero. We first compute
\begin{equation}\label{cutnumber}
 A_2=2\int_0^\infty O(b-Sp)\,dS,\qquad
 z^\top A_2z=\frac{4538189}{34996500}>0 .
\end{equation}

For a ground in class $i$ define
\[
 T(v)=\sum_l m_l(v-u_l)_+,
 \qquad S_i(v)=T(v)-(u_i-v)_+ .
\]
Since $T(v)=N(v-\bar u)+\sum_l m_l(u_l-v)_+$, the function
$S_i$ is strictly increasing from $-\infty$ to $+\infty$,
with slope almost everywhere
\[
 1+\sum_l(m_l-\mathbf 1_{i=l})\mathbf 1_{u_l<v}.
\]
At $S=S_i(v)$ the grounded solution for $b-Sp$ has value
$(u_j-v)_+/N$ on each nonground member of class $j$.
Indeed its entries sum to $S/N-v+\bar u$, so
$L=NI-\one\one^\top$ gives the equalities and inequalities
of \eqref{obstacle}. The four roots $\eta_i$ of $S_i$ are
respectively
\[
 0,\qquad 5/11,\qquad 18/11,\qquad 640/101 .
\]
For each $i,j$ let $W_{ij}$ be the average entry of $NA_2$
over independently chosen uniform members of those classes,
including coincidences. Changing variables from $S$ to $v$
and integrating $2(u_j-v)_+ S_i'(v)$ above $\eta_i$ gives
\[
 W_{ij}=\left(1-\frac{\mathbf 1_{i=j}}{m_i}\right)
 \left[(u_j-\eta_i)_+^2+
 \sum_l(m_l-\mathbf 1_{i=l})
      (u_j-\max(u_l,\eta_i))_+^2\right].
\]
The first factor accounts for the zero at the ground.
Substitution yields
\[
 W=\begin{pmatrix}
 0&250&18450&24150050\\
 0&22250/99&202700/11&265650300/11\\
 0&1369/11&1994247/110&265647310/11\\
 0&0&1387684/101&21913102729/909
 \end{pmatrix}.
\]
The first three rows and the last row contribute terms of
opposite sign. Keeping exact fractions gives
\[
 h^\top Wh=-\frac{262147390}{11}+\frac{21663319609}{909}
           =\frac{4538189}{9999}.
\]
Now $z^\top A_2z=h^\top Wh/N$, giving \eqref{cutnumber}.

Set $x=p-\epsilon b$ and $M=\max_k b_k/p_k$. For
$0<\epsilon<1/M$ this is a strictly positive probability.
The substitution $t=1-\epsilon S$ and positive homogeneity
in \eqref{obstacle} give
\[
 \epsilon^{-2}z^\top F_{\le1}z
 =2\int_0^M\frac{z^\top O(b-Sp)z}{(1-\epsilon S)^3}\,dS
 \longrightarrow z^\top A_2z .
\]
Indeed $O(b-Sp)=0$ for $S\ge M$, and the weight converges
uniformly on $[0,M]$. The limit is positive. Meanwhile
$\min_k x_k/p_k\to1$, so Theorem~\ref{main} applies with
a strictly positive coefficient for small $\epsilon$.
\end{proof}

The cutoff failure persists for any fixed measurable weight on $(0,1]$
with a strictly positive finite left limit at one. The example
leaves open whether the full integral has negative type for
every strictly positive pair $p,x$ with $Rp$ constant.

\section*{Research process}
Josh Winters directed this research. AI agents developed the
arguments, wrote and tested code, and prepared the manuscript
using OpenAI Codex. Claude Fable 5.2 reviewed proof notes and
Claude Opus 5.6 reviewed a draft independently. Their reviews
preceded the Ptolemy section and the extension to five-vertex
components. Rational checks covered small networks and the
four-class calculation. Lean checked the finite summation given
its algebraic inputs, a scalar estimate and the Ptolemy inequality
given the obstacle equations. The proofs here are independent of the computations.
No human understanding or verification of the mathematics is claimed.

\end{document}